\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array,microtype}
\usepackage[margin=28mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Structural Routes and Trade-offs in Polynomial Parametrizations of the Four-Cube Equation},pdfauthor={Wang Mite}}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb Z[\omega]}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rot}{\operatorname{rot}}
\newcommand{\cont}{\operatorname{cont}}
\title{Structural Routes and Trade-offs in Polynomial Parametrizations of the Four-Cube Equation}
\author{Wang Mite}
\date{Preprint v1.0 --- 14 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Once the existence of a finite integer polynomial cover of the four-cube equation has been established, the complexity of such covers becomes a separate research problem. We compare the original thirteen-parameter construction, its eleven-parameter Chinese remainder specialization, and a twelve-parameter construction based on conjugate base points. The last has total degree thirteen, including an independent multiplier. We prove its exact ordered integer coverage, give a division-free coefficient formula, and compare the fully expanded monomial counts of the three constructions. We also review the parameter and fixed-output-map minima, discuss further improvements and degree bounds reported by B.~Grechuk (personal communication), and distinguish expanded sparsity from the complexity of factored and regrouped expressions. Three quantitative measures generate twelve classes of unconstrained and budget-constrained optimization problems. Examples from classical parametrizations illustrate why elegance is not a single numerical invariant. The aim is to provide a framework for further research, not to claim global optimality of a particular formula.
\end{abstract}
\noindent\textbf{Keywords:} Diophantine equations; integer polynomial parametrization; Fermat cubic surface; Eisenstein integers; total degree; sparsity.

\section{Introduction and scope}
The identity $3^3+4^3+5^3-6^3=0$ illustrates a problem with a long history. Generating some integer solutions is quite different from generating every integer solution exactly by unrestricted integer inputs. In Example 11 of \cite{vaserstein}, Vaserstein posed the finite polynomial coverage question. Our two companion preprints \cite{main,minimum} address, respectively, existence with an explicit construction and the minimum number of parameters. Both were first released on Mandolin Maths Base on 6 December 2026 (Beijing time), then discussed in academic correspondence and published on Hexagon on 8 and 9 December, respectively. The present paper focuses instead on structural routes, complexity trade-offs, and new questions that arise once complete coverage is available.

For clarity we distinguish five objectives: individual solutions; partial parametrization; complete parametrization up to proportionality (allowing normalization and rescaling); direct complete integer coverage by a finite family; and direct complete coverage by a single fixed-output map. The fourth is our principal model. The fifth is strictly stronger and, for the four-cube equation in the integer-coefficient setting, is impossible. This does not diminish the value of the fourth. More stringent coverage need not be the sole criterion of mathematical elegance.

\subsection{The coverage model}
Write
\[
 S=\{(x,y,z,w)\in\Z^4:x^3+y^3+z^3+w^3=0\},
 \qquad \rot(x,y,z,w)=(x,z,w,y).
\]
A cover is a finite collection of maps $\Z^{n_j}\to S$ with integer-coefficient coordinate polynomials whose union of images is $S$. All input integers are independent and unrestricted. The output must equal the target coordinate by coordinate, without normalization, variable division, rejection, or subsequent scaling. A multiplier is allowed as a free input. We count $\rot^j G$, $j=0,1,2$, as three maps when the order of the output coordinates is fixed in advance, even when all use a single underlying formula.

The first two companion papers use this model. Earlier rational parametrizations and integral descriptions involving a variable common divisor (see \cite{choudhry,garel,zajta,elkies,butcher}) have different output requirements. The finite-cover existence result is noted in Grechuk's survey \cite{grechuk}. We distinguish our constructions and calculations below from the independently communicated improvements of Grechuk \cite{grechukpc}. No priority or global complexity-minimality assertion is made on the basis of a literature search.

\section{The common cubic and integral recovery}
For $T=(a,b,c)$ put
\begin{align*}
 P&=a^2+ab+b^2, & Q&=P-3c(a+b-c),\\
 A&=(a,c,-b,-c), & B&=(c,c-a,-c,b-c),\\
 F(T)&=QA+PB.
\end{align*}
Direct expansion gives
\begin{equation}\label{cubic}
 \sum_{j=1}^4(uA_j+vB_j)^3=(a-b)(u^2+uv+v^2)(Pu-Qv).
\end{equation}
In particular $\sum F_j^3=0$. With $(r,s,t)=(a-b,2a+b-3c,2a+b)$, the four cubic expressions in Elkies's theorem \cite{elkies} become $9(F_2,F_1,F_3,F_4)$ by substitution. We use this cubic as an auxiliary map, not as a direct integral cover.

We recall precisely the recovery facts used below from Sections 2--5 of \cite{main}. For a nonzero ordered target, remove its positive content $M$ and cyclically order its last three coordinates so that the resulting primitive tuple $X=(x,y,z,w)$ satisfies
\[
 x+y\equiv0\pmod3,\qquad U=x+z\equiv V=-y-w\not\equiv0\pmod3.
\]
The choice follows from the residues of cubes modulo nine. Put
\[
 H=U^2+UV+V^2,\quad p=(U+V)x-Vy,\quad q=Vx+Uy,
\]
\[
 g=\gcd(H,p,q),\qquad T_*=(a,b,c)=(p,p-H,q)/g.
\]
Then $h=a-b>0$, $3\nmid h$, and $T_*$ is primitive. The recovery and common-factor identities are
\begin{align}
 VF(T_*)&=hP X, & F(T_*)/D&=\operatorname{sgn}(V)X,\label{ratio}\\
 d_1&=\gcd(c,P), &d_2&=\gcd(a+b-c,P),\nonumber\\
 d_3&=\gcd(h,a^2-ac+c^2), &D&=\cont(F(T_*))=d_1d_2d_3.\label{content}
\end{align}
The $d_i$ are positive, pairwise coprime and prime to three. These facts include prime powers and are not merely squarefree divisibility statements. The norm-direction lemma of \cite{main} provides pairs $(r_i,s_i)$ with $d_i=r_i^2+r_is_i+s_i^2$ such that $T_*$ is a scalar multiple modulo $d_i$ of the corresponding vector
\begin{equation}\label{directions}
 L_1=(r_1,s_1,0),\quad L_2=(r_2,s_2,r_2+s_2),\quad L_3=(r_3,r_3,-s_3).
\end{equation}
For $d_i>1$ we may take $s_i$ invertible modulo $d_i$. To recall why, for a primitive norm congruence $m^2+mn+n^2\equiv0\pmod d$, $n$ is invertible modulo $d$. The kernel of $\E\to\Z/d\Z$, $\omega\mapsto mn^{-1}$, is a principal ideal of index $d$ (the Eisenstein ring is norm-Euclidean). A generator $r-s\omega$ has norm $d$ and $s$ is a unit modulo $d$, since the kernel contains $mn^{-1}-\omega$. Apply this to $(a,b)$ for $d_1,d_2$ and $(a,-c)$ for $d_3$. The remaining coordinate in each case follows from the defining gcd. For $d_i=1$ the congruence is vacuous. In forward evaluation no coprimality or nonvanishing restriction is imposed.

\section{Thirteen and eleven parameters: the CRT route}
Use three free integer pairs $(r_i,s_i)$, three independent coefficients $h_i$, an integer vector $Z=(u,v,n)$ and a multiplier $k$. Define $d_i$ and $L_i$ as above, and write
\[
 D=d_1d_2d_3,\qquad E_i=\prod_{j\ne i}d_j,\qquad
 R= DZ+\sum_{i=1}^3 E_i h_i L_i.
\]
Let $G_{13}$ be the polynomial quotient $kF(R)/D$, in the following precise sense. In $F(Z+\sum_i h_i L_i)$ multiply each term having exponents $m_i\le2$ in the $h_i$ by $\prod_i d_i^{2-m_i}$. The remaining terms are $h_i^3F(L_i)$; replace them by $h_i^3 E_i^2 K_i$, where
\begin{align*}
 K_1&=(r_1,-r_1,-s_1,s_1),\\
 K_2&=(2r_2+s_2,r_2+2s_2,-r_2-2s_2,-2r_2-s_2),\\
 K_3&=3(r_3,-r_3-s_3,-r_3,r_3+s_3).
\end{align*}
Indeed $F(L_i)=d_i K_i$; multiply the resulting sum by $k$. This gives integer polynomials and $DG_{13}=kF(R)$. Since $D$ is a nonzero polynomial, the identity $D^3\sum_j(G_{13})_j^3=k^3\sum_j F_j(R)^3=0$ implies $\sum_j(G_{13})_j^3=0$ in the integral polynomial ring. It consequently holds also at inputs with $D=0$.

To recover an arbitrary target, take the $d_i,L_i$ of Section 2. Choose $h_i$ such that $E_i h_i L_i\equiv T_*\pmod{d_i}$. Then $T_*-\sum E_i h_i L_i$ is divisible coordinatewise by $D$. Choose $Z$ to be its quotient by $D$ and $k=M\operatorname{sgn}(V)$. Equations \eqref{ratio}--\eqref{content} yield exact output in the selected order; $k=0$ gives the zero target. Three cyclic orders therefore cover $S$.

The eleven-parameter specialization sets all three $h_i=t$. This does not lose coverage: choose $t\equiv h_i\pmod{d_i}$ by CRT, and replace $Z$ by
\[
 Z'=Z+\sum_{i=1}^3 \frac{h_i-t}{d_i}L_i\in\Z^3.
\]
The vector $R$ is unchanged. The proof uses CRT only to establish existence of preimages, not to evaluate the map. Thus the parameter budget falls from $3+6+3+1$ to $3+6+1+1$. Denote the result by $G_{11}$. The six-factor expression in \cite{main}, equations (1)--(2), is the same map by its identity $DG_{11}=kF(R)$. The earlier compact Eisenstein expression in the construction notes instead absorbs $h_1$ into two ring coefficients and merges $h_2,h_3$; it is another presentation of the recovery mechanism, not the source of the monomial counts below.

\paragraph{Worked CRT recovery.} For $(3,4,5,-6)$ the selected order is $(3,-6,4,5)$; $T_*=(10,-9,-13)$, $(d_1,d_2,d_3)=(13,7,19)$ and $D=1729$. Use the pairs $(4,-1),(2,1),(-3,-2)$, $Z=(-2,0,-3)$, $(h_1,h_2,h_3)=(3,6,4)$ and $k=1$. The independent-coefficient map gives $(3,-6,4,5)$. Taking $t=783$ gives residues $3,6,4$ and $Z'=(-341,72,-418)$, hence precisely the same vector $R$ and the same output. Applying $\rot$ produces the original ordered target. This illustrates the compression, not a bound on the size of preimages. The different pairs and $t=4$ in \cite{main}, Section 1.2, give a smaller preimage for this example.

\section{Twelve parameters: a conjugate-base-point route}
The following construction uses the base points from the test family of \cite{minimum}, Section 2:
\[
 b_1=(\omega,1,0),\quad b_3=(\omega,1,1+\omega),\quad
 b_5=(-\omega,-\omega,1),\qquad b_{2j}=\overline{b_{2j-1}}.
\]
Here $\omega^2+\omega+1=0$. Each $F(b_i)=0$ by direct substitution. Write $e_{2j-1}=r_j-s_j\omega$ and $e_{2j}=\bar e_{2j-1}$, so $D=\prod_{i=1}^6 e_i$. Set $D_i=\prod_{j\ne i}e_j$ and $C=(1,0,0)$. Choose freely $y_1,y_3\in\E$, set $y_2=\bar y_1$, $y_4=\bar y_3$, and choose a free integer $y_5=y_6=t$. With the multiplier $k$ the budget is $6+4+1+1=12$. Define
\begin{equation}\label{twelve}
 R_{12}=DC+\sum_{i=1}^6D_i y_i b_i,\qquad G_{12}=kF(R_{12})/D.
\end{equation}
\begin{theorem}\label{main12}
 Equation \eqref{twelve} defines a division-free integer polynomial map of total degree thirteen (including $k$). The images of $G_{12},\rot G_{12},\rot^2G_{12}$ cover $S$.
\end{theorem}
\begin{proof}
 \emph{Polynomial formula.} Put $B_0=C$, $B_i=y_i b_i$ for $i>0$. For $m=(m_0,\ldots,m_6)$ with $\sum m_i=3$, let $C_m$ be the vector coefficient of $\prod z_i^{m_i}$ in $F(\sum_{i=0}^6 z_iB_i)$. Then the actual direct formula is
\begin{equation}\label{coeff}
 G_{12}=k\!\sum_{\substack{|m|=3\\m_i\le2\ (i>0)}} C_m\prod_{i=1}^6 e_i^{2-m_i}.
\end{equation}
The omitted terms have $m_i=3$ for some $i>0$ and vanish because $F(B_i)=0$. All exponents are nonnegative. Conjugation swaps adjacent indices and leaves the sum fixed, so its ordinary coefficients are integers. Multiplication by $D$ gives $kF(R_{12})$ by homogeneity. As before, cancelling the nonzero polynomial $D^3$ in the polynomial identity proves the cubic identity for all inputs, including zero norm inputs. Every surviving term has $9+m_0$ factors from the $e_i$ and $3-m_0$ from the $y_i$, and one factor $k$. Thus it is homogeneous of degree thirteen; it is not the zero map, as the example below shows.

 \emph{Integral recovery.} Use the recovery of Section 2 with $d_j$ and $L_j$ chosen there. The conjugate pairs have products $d_j$. In this proof put $E_j=\prod_{l\ne j}d_l$ and $W_j=\Tr(\bar e_{2j-1} b_{2j-1})$, where $\Tr(\xi)=\xi+\bar\xi$ is taken coordinatewise. For $(r,s)=(r_j,s_j)$ the three vectors are respectively
\[
 (-r-2s,2r+s,0),\quad (-r-2s,2r+s,r-s),\quad(r+2s,r+2s,2r+s).
\]
For $d_j>1$ they are unit multiples modulo $d_j$ of $L_j$. Indeed $s$ is a unit, and $(2r+s)^2=4d_j-3s^2$ shows that $2r+s$ is a unit because $3\nmid d_j$. The relation
\[
 (-r-2s)s-r(2r+s)=-2d_j
\]
proves the first two assertions by matching the second coordinate; the third follows by matching the last coordinate, whose sign is reversed in $L_3$. The remaining coordinates follow from the displayed forms. Thus one can choose $t$ by CRT with $tE_j W_j\equiv T_*\pmod{d_j}$ for all $j$, obtaining
\begin{equation}\label{trace-recovery}
 T_*=D Z+t\sum_{j=1}^3 E_jW_j,
 \qquad Z\in\Z^3.
\end{equation}
This explicitly connects the conjugate-base-point formulation to the previous norm-direction recovery. Each $W_j$ has its first two coordinates congruent modulo three. Since $3\nmid (T_{*,1}-T_{*,2})D$, we have $Z_1-Z_2\not\equiv0\pmod3$. Reverse the signs of $T_*,Z,t$ together if needed, and denote the sign by $\epsilon\in\{1,-1\}$, so now $Z_1-Z_2\equiv1\pmod3$. We restore the sign in $k$ at the end.

 The lattice $\Lambda=\{(p,q,r)\in\Z^3:p-q\equiv0\pmod3\}$ is exactly generated by $\Tr(w_1b_1)+\Tr(w_3b_3)$ for $w_1,w_3\in\E$. Indeed
\[
 \Tr((a+b\omega)b_1)=(-a-b,2a-b,0),
 \quad \Tr(b_3)-\Tr(b_1)=(0,0,1).
\]
The first expression spans the indicated plane lattice (determinant three), and the second supplies the remaining coordinate. Thus $Z-C=\Tr(w_1b_1)+\Tr(w_3b_3)$ for suitable $w_1,w_3$. Set $y_1=t+e_1w_1$, $y_3=t+e_3w_3$, and use their conjugates and $y_5=y_6=t$. Since $D_i e_i=D$, \eqref{twelve} now gives $R_{12}=\epsilon T_*^{\rm orig}$, where $T_*^{\rm orig}$ denotes the original recovered triple before the possible sign change. By cubic homogeneity and \eqref{ratio}, choose $k=\epsilon M\operatorname{sgn}(V)$, with $V$ from the original target. Then $G_{12}$ equals the selected ordered target exactly. Undo the cycle. Zero is obtained with $k=0$. The recovery used all nonzero targets, not merely a dense set or the nontrivial primitive solutions.
\end{proof}

\paragraph{Examples.} With all $e_{2j-1}=1$, $y_1=\omega$, $y_3=1$, $t=0$, $k=-1$, the construction gives $R_{12}=(-1,1,1)$, $D=1$, and $G_{12}=(3,-6,5,4)$.
For the same selected target as the CRT example, use the original three norm pairs. In \eqref{trace-recovery} the residues are $(7,4,18)$; $t=683$, $Z=(747,-604,190)$, and $Z_1-Z_2\equiv1\pmod3$. Taking $w_1=-640-296\omega$ and $w_3=190$ gives $y_1=-1581-1528\omega$, $y_3=1063-190\omega$. With $k=1$ this recovers $R_{12}=(10,-9,-13)$ and $G_{12}=(3,-6,4,5)$.

\section{Why at least three fixed output maps are necessary}
\begin{proposition}[Reproduced from \cite{main}, Section 6]
 Any finite cover of the ordered set $S$ by integer-coefficient polynomial maps needs at least three maps. Three suffice for each construction above.
\end{proposition}
\begin{proof}
 For any map $f=(f_1,f_2,f_3,f_4)$ in the cover, integer-lattice Zariski density gives $\sum f_i^3=0$ as a polynomial identity. In $\mathbb F_3[\mathbf t]$, this says $(\sum f_i)^3=0$, hence $\sum f_i=3m$ over $\Z[\mathbf t]$. Let $s=f_1+f_2+f_3$. Substituting $f_4=3m-s$ yields
\[
 (f_1+f_2)(f_2+f_3)(f_3+f_1)=3m(s^2-3ms+3m^2).
\]
The polynomial ring over $\mathbb F_3$ is a domain. One of the three pair sums is identically zero modulo three; its complementary pair sum is too. Thus the map has a fixed complementary pairing for every input. The three ordered tuples
\[
 (3,4,5,-6),\quad (3,5,-6,4),\quad (3,-6,4,5)
\]
have unique complementary zero-sum pairings modulo three: $(14)(23)$, $(13)(24)$, and $(12)(34)$ respectively. No one map hits two of them. The upper bound follows from recovery. This proof does not establish an analogous map-count lower bound for rational-coefficient integer-valued polynomials.
\end{proof}

\section{Parameter, degree, and sparsity are separate objectives}
The companion minimum-parameter preprint \cite{minimum} proves that any finite cover of all integer points has at least one map with at least eleven free parameters. If only primitive targets must be covered, with nonprimitive outputs allowed, the minimum is ten. These bounds allow any finite number of maps and arbitrary degrees; they also hold for integer-valued rational polynomials by finite residue-class substitution. The latter argument can increase the number of maps, so it does not transport the three-map lower bound. The primitive bound is attained by fixing $k=1$ in the eleven-parameter map and absorbing a required sign into $(Z,t)$. This is not a cover of all multiples: Section 1 of \cite{minimum} shows that $(15,-30,25,20)$, in any order, is missed at $k=1$. Thus the global multiplier matters in the stated model.

The lower-bound proof in \cite{minimum} uses gcd functions on a test family, eleven independent cotangent classes, a forced polynomial inverse branch (using Hilbert irreducibility, prime selection and density of primitive values), and an inert-prime argument forcing a content level for all-integer coverage. We cite this as a previously published preprint result, not as a new proof here. We use the stated theorem of the companion preprint as a previously established result; its verification status is distinguished from that of the new constructions below.

Define $d(n)$ as the least possible maximum total degree across a finite cover with at most $n$ unrestricted integer inputs per map. By the parameter theorem there is no such cover for $n<11$. For $n\ge11$, $d(n)$ is defined, is a positive integer, and is nonincreasing. Our exact degree and expanded monomial counts, measured in the original independent variables, are as follows.
\begin{center}
\small
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
Inputs & Maps & Degree & $x$ & $y$ & $z$ & $w$ & Total\\
\midrule
13 & 3 & 16 & 3699 & 4538 & 3699 & 4538 & 16474\\
11 & 3 & 16 & 3699 & 4538 & 3699 & 4538 & 16474\\
12 & 3 & 13 & 3187 & 3237 & 3217 & 3069 & 12710\\
\bottomrule
\end{tabular}
\end{center}
The first two rows use the symmetric CRT expressions of Section 3, not all possible eleven- or thirteen-parameter formulas. Their degree-sixteen component is $kD^2 F(Z)$, nonzero because $F$ is nonzero. Indeed $DZ$ has degree seven, and each $E_i h_iL_i$ has degree six. The twelve-parameter formula is homogeneous of degree thirteen by Theorem \ref{main12}. Setting $k=1$ lowers each degree by one and does not change the number of nonzero monomials. Counts are per unrotated four-coordinate map after collecting like terms; rotation only permutes them. The counts were recomputed by exact integer-polynomial expansion and exact division in a polynomial ring, checking zero remainders; this calculation is a complexity measurement, not the proof of coverage.

Consequently
\[
 d(11)\le16,\qquad d(n)\le13\quad(n\ge12).
\]
These are constructive upper bounds. Neither strict inequality $d(12)<d(11)$ nor the optimality of degree thirteen is established. Monotonicity and the integer lower bound imply eventual stabilization of $d(n)$, but give neither its final value nor the first index of stabilization. We also make no claim of minimal expanded monomial count. The table contains only the three constructions proved here; none of the communicated bounds discussed next is needed for their coverage proofs.

\section{Further improvements and reported degree bounds}
\label{sec:grechuk}
After reading the initial four-cube preprint, B.~Grechuk communicated a shorter construction and further theoretical results on 7 December 2026 \cite{grechukpc}. His permission to include these results was received on 14 December. The communicated construction attains complete coverage with eleven inputs at degree fourteen. An independent overall multiplier gives a twelve-input, degree-thirteen variant; a ten-input variant of degree fifteen covers the primitive targets, with nonprimitive outputs allowed. He also gave a different proof route for the parameter lower bounds, based on algebraic geometry. We do not reproduce his formulas or proofs.

\subsection{The effect of a composite multiplier}
It is important to distinguish the main polynomial tuple from the complete tuple including an overall multiplier. The eleven-parameter CRT construction has an independent linear multiplier. In Grechuk's eleven-input construction the multiplier is a degree-two polynomial in already existing inputs. Our exact expansion of the communicated expressions, using the same convention as above, gives the following comparison. Here ``core'' means only the tuple after separating the designated overall multiplier, not a claim of a canonical factorization or of the same coverage by the core alone.
\begin{table}[htbp]
\centering\small
\caption{Expanded term counts and degrees with and without the designated multiplier. Counts are per four-coordinate tuple.}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Construction & Inputs & Core deg. & Full deg. & Core terms & Full terms\\
\midrule
Original CRT & 11 & 15 & 16 & 16474 & 16474\\
Fixed-vector construction & 12 & 12 & 13 & 12710 & 12710\\
Grechuk, composite & 11 & 12 & 14 & 6690 & 18185\\
Grechuk, independent & 12 & 12 & 13 & 6690 & 6690\\
\bottomrule
\end{tabular}
\label{tab:core}
\end{table}
The last two rows are our counts of Grechuk's communicated formulas, not counts asserted in his report. The independent multiplier preserves the core monomial count. A composite multiplier reuses the inputs but can increase the fully expanded count when multiplied into each coordinate. Thus his eleven-input improvement is substantial even though its full expansion has more terms: the maximum degree is reduced, and the core has substantially fewer terms. His independent-scale variant has the smallest expanded count among the constructions compared here. The shorter factored expressions noted in his report and the counts in Table~\ref{tab:core} are different measures of simplicity. The communicated formulas and their computational representation are not included in the reproducibility files.

\subsection{Status of degree bounds}
Grechuk \cite{grechukpc} reports that any finite polynomial cover of primitive targets must contain a map of total degree at least eight, and that a cover of all integer targets must contain a map with at least eleven inputs and degree at least nine. He further reports a degree-fourteen lower bound when every map uses at most eleven inputs and the six exceptional coordinates of the algebraic-geometric lift of each reduced coprime tuple, associated with the six centres of the common cubic, are affine-linear in the original inputs. This is a restriction on the lifting structure, not a bound for arbitrary eleven-parameter maps. The proofs of these lower bounds have not been independently checked in full for this paper. Their attribution and status must remain separate from the proved constructions of Sections 3--4.

With the reported general bounds and improved constructions taken into account, the provisional ranges are
\[
 9\leq d(11)\leq14,\qquad 9\leq d(n)\leq13\quad(n\geq12).
\]
Our own constructions alone give $d(11)\leq16$ and $d(n)\leq13$ for $n\geq12$. The reported fourteen-degree lower bound applies only to the specified restricted class. The unrestricted value $d(11)$ and the eventual stable value of $d(n)$ remain open. None of the communicated results is used to prove Theorem~\ref{main12}.

\section{An optimization framework for elegant formulas}
\label{sec:optimization}
\subsection{Elegance rather than perfection}
Completeness is a mathematically definite property. Elegance is multidimensional. A formula may minimize the number of inputs, another may have smaller total degree or fewer expanded monomials, and a third may expose a more natural symmetry or a common construction principle. The word ``elegant'' leaves room for these different preferences, whereas ``perfect'' might suggest a unique, absolute optimum. Our preference is for coherent layers, shared intermediate quantities, symmetry, and a unified construction; we consider the numerical measures alongside these structural properties.

A useful distinction is between two forms of term structure. For example,
\begin{align*}
  a^2x+a^2y+abx+aby+b^2x+b^2y
   &=(a^2+ab+b^2)(x+y)\\
   &=PQ,\\[-2pt]
  P&=a^2+ab+b^2,\quad Q=x+y.
\end{align*}
The fully expanded polynomial has six nonzero monomials. The factored and regrouped form exposes two factors; the last expression also allows the intermediate quantities to be shared between outputs. Full expansion with collected terms is canonical once the free variables and coefficient ring have been fixed. Regrouping is not canonical and includes partial factorization, grouping of summands, and shared subexpressions. A smaller expression can result from a different polynomial map or from a better representation of the same map. These are distinct optimization questions.

A comparison of factored representations requires an explicit complexity model: permissible arithmetic operations, treatment of powers and constants, and whether repeated intermediate quantities are counted once or repeatedly. Other useful dimensions are coefficient magnitudes, the number of distinct variables and total factors in each monomial, parameter reuse, symmetry, and the difficulty of integer recovery. We do not prescribe a numerical weighting for these features. Pareto comparison can preserve constructions that are better in different dimensions. In particular, the thirteen-parameter construction is an explanatory baseline, not a claim of numerical optimality. The fixed-vector lattice construction changes the integer inputs to the same cubic; it does not claim a new rational parametrization of the surface.

\subsection{Twelve classes of optimization problems}
For a finite covering family $\mathcal F$, define
\begin{align*}
 p(\mathcal F)&=\max_{f\in\mathcal F} n(f),\\
 d(\mathcal F)&=\max_{f\in\mathcal F}\max_{1\leq i\leq4}\deg f_i,\\
 t(\mathcal F)&=\max_{f\in\mathcal F}\sum_{i=1}^4\#\operatorname{supp}(f_i).
\end{align*}
Here $n(f)$ counts unrestricted free integer inputs, and $\operatorname{supp}$ means the set of exponent vectors with nonzero coefficients in the original free variables. A zero coordinate contributes zero terms. Constant or unused inputs are not counted as necessary free parameters. We also record the number of fixed-output maps and, separately, total family complexity, counting an identical common expression only once when cyclic orders are its sole duplication. This prevents an arbitrary increase in the number of maps from being mistaken for a simplification of the whole family.

The three unconstrained single-objective problems minimize $p$, $d$, or $t$. Only the first has a known exact value in the present model, by \cite{minimum}. The other two remain open. The following nine classes arise by bounding one or two of the other measures:
\begin{table}[htbp]
\centering\small
\caption{Nine constrained optimization modes. Each budget is an upper bound.}
\begin{tabular}{@{}lll@{}}
\toprule
Objective & Budget(s) & Example question\\
\midrule
$d$ & $p\leq P$ & Minimum degree with at most 11 inputs?\\
$t$ & $p\leq P$ & Fewest terms with at most 12 inputs?\\
$p$ & $d\leq D$ & Minimum inputs at degree at most 13?\\
$t$ & $d\leq D$ & Fewest terms at degree at most 12?\\
$p$ & $t\leq T$ & Minimum inputs with at most 10,000 terms?\\
$d$ & $t\leq T$ & Minimum degree with at most 1,000 terms?\\
$p$ & $d\leq D,\ t\leq T$ & At most degree 13 and 5,000 terms?\\
$d$ & $p\leq P,\ t\leq T$ & At most 12 inputs and 10,000 terms?\\
$t$ & $p\leq P,\ d\leq D$ & At most 13 inputs and degree 14?\\
\bottomrule
\end{tabular}
\end{table}
These examples are research questions, not assertions of feasibility. They lead, for instance, to the functions
\begin{align*}
 t(P,D)&=\min\{t(\mathcal F):p(\mathcal F)\le P,\ d(\mathcal F)\le D\},\\
 d(P,T)&=\min\{d(\mathcal F):p(\mathcal F)\le P,\ t(\mathcal F)\le T\},
\end{align*}
with value $+\infty$ if the feasible set is empty. Analogous definitions give the other constrained problems. The parameter-budget function $d(n)$ discussed above is nonincreasing and eventually constant. Its stabilization index is itself an interesting question. Similar monotonicity holds for other upper-budget functions where feasible. These formal questions can be investigated without agreeing on a single aesthetic score. Additional restrictions, such as a fixed number of maps or a specified structural complexity model, generate further classes of questions.

\section{Relaxed coverage and classical examples}
\label{sec:classical}
Direct complete integer coverage is the entry condition for the central model, not a universal condition of mathematical value. If one permits normalization after evaluation, or asks only for a family of solutions rather than all solutions, many beautiful classical formulas become available. They should be compared within their actual coverage classes.

\subsection{A two-parameter quadratic identity}
Ramanujan's example (see Reznick \cite{reznick}) can be written as the four-tuple
\begin{align*}
 &(3u^2+5uv-5v^2,\ 4u^2-4uv+6v^2,\\[-2pt]
 &\qquad 5u^2-5uv-3v^2,\ -6u^2+4uv-4v^2).
\end{align*}
The cubes sum identically to zero. With $(u,v)=(1,0)$ it produces $(3,4,5,-6)$. Two unrestricted inputs, degree two, and twelve expanded terms make it an attractive partial parametrization. The second and fourth entries are always even, so even with permutations it cannot directly attain the all-odd solution $(1,1,-1,-1)$. Its simplicity should not be confused with the stronger complete-cover requirement.

\subsection{A symmetric cubic representation}
Elkies \cite{elkies} gives a complete rational parametrization up to proportionality with three homogeneous input coordinates. The displayed cubic coordinates have eight monomials each. After a linear change of variables, he gives a common cubic
\begin{align*}
 H(a,b,c)={}&9a^3+9a^2b+3a^2c+3ab^2-6abc\\
 &+3ac^2+3b^3+3b^2c+bc^2+c^3,
\end{align*}
whose four outputs are
\[
 H(a,b,c),\ H(-a,b,-c),\ H(-a,-b,c),\ H(a,-b,-c).
\]
The full tuple now has forty expanded terms rather than thirty-two, yet the common cubic and sign changes display its symmetry much more clearly. This is a classical example of a structural improvement that increases expanded term count. The existence of a proportional rational parametrization is not the existence of a direct exact integer cover.

These and other constructions, including the normalization-based results of \cite{choudhry,garel,butcher,zajta}, motivate a parallel optimization programme for relaxed coverage classes. The claims of completeness must always refer to the specified class. A symbolic specialization of one construction to another requires identities, not merely the agreement of a few numerical outputs.

\section{Conclusion and further directions}
The arithmetic recovery of a common factor and its elimination at the polynomial level give a way to turn a classical cubic direction into an exact integer point. The CRT route preserves coverage while reducing the input count, and the conjugate-base-point route illustrates how adding a parameter may reduce degree and expanded term count. The communicated improvements further illustrate the trade-off between independent and composite multipliers. None of these comparisons proves that a single construction is best in every sense.

The next questions concern exact degree and sparsity minima, the constrained problems of Section~\ref{sec:optimization}, and the structure of factored and layered representations. Bilinear and skew-symmetric formulations may be useful exploratory tools, but without a division-free polynomial map and a complete integer recovery proof they are not additional covers. Extensions to more cubes require new arguments. There is no need to settle all these questions within one paper: the purpose of this framework is to make the directions precise enough that other researchers can investigate them independently.

\section*{Acknowledgments}
I thank Bogdan Grechuk for his suggestions, for sharing his improved constructions and theoretical bounds, and for granting permission to discuss those results here. The attribution to personal communication does not imply that the present article has undergone his mathematical review.

\section*{Verification, reproducibility, and disclosure}
The companion eleven-parameter formula has been machine-checked in Lean for soundness and exact ordered coverage; see \cite{palomar,main}. This does not certify the three-map or parameter lower bounds merely by certifying that formula. According to the author's current verification status, the minimum-parameter formalization has passed verification and is undergoing editorial review; a public record of the finalized lower-bound verification is to be added when available. The lower-bound theorem is cited from the existing mathematical preprint. No new Lean verification is claimed for the twelve-parameter theorem or for the complexity comparisons in this paper. The finite polynomial cancellation and the integral recovery proof are supplied above. Exact integer polynomial computations reproduce the degrees and counts of our three formulas, as well as the stated examples. The communicated formula counts were checked separately; their private source is not distributed. OpenAI ChatGPT and Codex assisted the mathematical exploration, symbolic checks, and preparation of the text.

\end{document}